\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,hyperref,microtype,array}
\usepackage{upquote}
\hypersetup{hidelinks,pdfauthor={Maurice Lenoir},pdftitle={Multiparameter exponential sums: a carry-graph approach to Katz--Tiep Theorem 11.2.3}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbb G_m}\newcommand{\A}{\mathbb A}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\geom}{\mathrm{geom}}\newcommand{\arith}{\mathrm{arith}}
\newcommand{\SL}{\operatorname{SL}}\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\PSU}{\operatorname{PSU}}
\title{Multiparameter Exponential Sums, Carry Graphs and the E\~ne Product\\[4pt]\large An independent approach to the finiteness assertions of Katz--Tiep, Theorem 11.2.3}
\author{Maurice Lenoir}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
This article is a sequel to \emph{Hypergeometric Sheaves with Finite Monodromy: A Carry-Graph Algorithm and the E\~ne Product}. We extend its carry-graph and Witt-ghost method to the multiparameter systems of Katz--Tiep. Passing to a torus of coefficients gives a single product of Gauss sums for every nonexceptional Mellin character. An external tensor product with the dual removes the need to assume a finite arithmetic determinant for an arbitrary multiplicative twist. We obtain an exact finite graph test for geometric finiteness for every fixed tuple of exponents and character order. A digit-sum argument proves finiteness uniformly in all four infinite families of Theorem 11.2.3, and explicit integer potentials prove it in all six exceptional cases. An independent bounded enumeration detects additional finite-monodromy cases in characteristic two which are absent from the literal list in the online manuscript because of the condition $q^n>8$. These cases have exact finiteness certificates, but we do not prove that adjoining them to the list yields an exhaustive classification. The graph decides finiteness for each fixed input; the global exhaustion of all possible inputs remains unproved. We also independently identify the group in case (ix), but not the other finite groups.
\end{abstract}

\section{The question and the extent of the result}
This article is a sequel to \cite{Revised}, where the e\~ne product and the big Witt ring were used to express the integrality criterion for finite monodromy, and weighted carry graphs were introduced to turn digit-sum inequalities into exact finite-state tests. Here we extend that approach to the multiparameter families in Katz--Tiep's Theorem 11.2.3. Our aim is both to recover the positive finiteness assertions independently and to test the completeness of the displayed list, without using it to select the inputs of the computation.

We use the online manuscript \texttt{kt18\_141.pdf}, pp.~274--277, rather than assuming that the numbering and wording are unchanged in the published book \cite{KT}. Put
\[
 E=(E_0,\ldots,E_k)=(A,B_1,\ldots,B_k),\qquad
 A>B_1>\cdots>B_k\geq1,\quad k\geq2,
\]
where $p\nmid\prod E_i$ and $\gcd(E_0,\ldots,E_k)=1$. Let $\theta$ be a multiplicative character of order $r$ prime to $p$, defined over a finite extension of $\F_p$ and extended by norms. The convention at zero is $\theta(0)=0$ for nontrivial $\theta$ and $1(0)=1$. The system in question has trace
\begin{equation}\label{orig}
 -\sum_{x\in K}\theta_K(x)\psi_K\left(x^A+\sum_{i=1}^k t_i x^{B_i}\right),
 \qquad K=\F_{p^f}.
\end{equation}
Its rank is $D=A-1$ for the trivial character and $D=A$ otherwise. We normalize by $(\sqrt p)^{-f}$, choosing a fixed algebraic square root. This is a constant twist and does not change the geometric monodromy group. The resulting sheaf is denoted $\mathcal H$.

The approach below is independent of Theorems 10.2.6, 10.3.13, 10.3.14 and 11.2.3 of \cite{KT} as finiteness or classification inputs. We use standard lisse sheaf theory, purity, Chebotarev, Stickelberger's valuation formula and, for one group identification, the classical finite subgroups of $\SL_2(\mathbb C)$. The theorem of Katz--Tiep is used as a target for comparison, not as a premise of our graph tests. The distinction between an exact pointwise decision procedure and a closed-form exhaustive classification is essential. For a fixed admissible input, the graph tests all relevant extension degrees at once, so a positive certificate is unconditional, not merely numerical evidence from finitely many fields. In contrast, the search over exponent tuples, characteristics and character orders is bounded. It reveals genuinely missing finiteness cases in the literal online statement, but it does not exclude further missing cases outside the search range. Thus our result supplies a certified enlargement of the displayed list, not a proof of its global completeness.

\section{The coefficient torus and the Witt criterion}
\subsection{Allowing the leading coefficient to vary}
Let $X=\Gm\times\A^k$ and $T=\Gm^{k+1}\subset X$. On $X$ consider the normalized sheaf $\mathcal V$ with trace
\begin{equation}\label{sum}
 -p^{-f/2}S_{E,\theta,K}(s),\qquad
 S_{E,\theta,K}(s)=\sum_{x\in K}\theta_K(x)\psi_K\left(\sum_{i=0}^k s_i x^{E_i}\right),
 \quad s_0\ne0.
\end{equation}
Here and below the notation $p^{f/2}$ denotes the chosen power of $\sqrt p$. To see why this is the right enlargement, make the finite \'{e}tale base change $s_0=u^A$ and put $y=ux$. The resulting trace is $\theta_K(u)^{-1}$ times that of $\mathcal H$ at $t_i=s_i u^{-B_i}$. This is an isomorphism of the corresponding sheaves by change of variable in compactly supported cohomology. The Kummer factor has finite order. Thus
\begin{equation}\label{equivtorus}
 G_\geom(\mathcal H)\text{ finite}\ \Longleftrightarrow\
 G_\geom(\mathcal V)\text{ finite}\ \Longleftrightarrow\
 G_\geom(\mathcal V|_T)\text{ finite}.
\end{equation}
The first equivalence uses finite-index descent for the cover and the fact that the parameter transformation is an isomorphism on the cover. The second uses surjectivity of the fundamental group of a dense open in a normal connected variety. The same surjectivity holds for arithmetic fundamental groups. In particular we need not prove trace integrality separately on every coordinate stratum.

\subsection{Purity and geometric irreducibility}
The cohomological realization of \eqref{sum} is the first compactly supported cohomology of the Artin--Schreier sheaf of the displayed polynomial, tensored with a Kummer sheaf if $\theta\ne1$. Since the leading exponent is prime to $p$ and its coefficient is nonzero, the local monodromy at infinity is wild with no invariant part. The nontrivial Kummer factor has no invariant part at zero either. These facts give the stated rank, purity of weight one before normalization, and lissity (also by the cover above). We recall a direct proof of geometric irreducibility on $X$.

Write $Q=p^f$, $M=Q-1$, and $b=\gcd(B_1,\ldots,B_k)$. In the mean square of \eqref{sum} over $s_0\in K^\times$, $s_i\in K$ for $i\geq1$, additive orthogonality leaves only pairs $(x,y)$ with $x^{B_i}=y^{B_i}$ for all $i$. There are $Q$ diagonal pairs (or $Q-1$ for a nontrivial twist). For an off-diagonal pair the ratio $y/x$ is a nonidentity $b$-th root of unity; the gcd hypothesis forces $x^A\ne y^A$. Averaging over $s_0$ gives $-1/M$ for each such pair. The number of off-diagonal pairs is at most $(b-1)M$. Consequently
\[
 \frac{1}{M Q^k}\sum_{s\in X(K)}|p^{-f/2}S_{E,\theta,K}(s)|^2=1+O(Q^{-1}).
\]
By the trace formula and the weight estimate \cite{Deligne}, the mean is the trace of the appropriate arithmetic Frobenius on the geometric coinvariants of $\operatorname{End}(\mathcal V)$, up to $O(Q^{-1/2})$. The invariant and coinvariant dimensions agree by geometric semisimplicity. The eigenvalues on this weight-zero space have absolute value one. Since their power sums converge to $1$ as $f$ runs through multiples of the base degree, the space has dimension one (multiply by the conjugate of each unit eigenvalue to the relevant power and take Ces\`aro means). Thus $\mathcal V$ is geometrically irreducible. The restriction to $T$ is also geometrically irreducible.

\subsection{Spectral ghosts and cancellation of constant twists}
For a Frobenius polynomial $P(Z)=\det(1-ZF)$, write
\[
 w_j(P)=-j[Z^j]\log P=\tr(F^j),\qquad
 P\star Q=\prod_{i,h}(1-\alpha_i\beta_h Z).
\]
The e\~ne product convention is that $w_j(P\star Q)=w_j(P)w_j(Q)$. In the usual big Witt ring the associated element is $P^{-1}$, whose ghosts are the $w_j(P)$; see \cite{Revised,Ene}. Direct sums correspond to ordinary polynomial multiplication. At a point over $\F_{p^f}$, $w_j$ is the trace after base extension to $\F_{p^{fj}}$.

We use the following standard spectral implication, recalling its proof to specify exactly what is needed. A semisimple weight-zero local system with Frobenius polynomials in a fixed number field and all Frobenius traces algebraic integers has finite arithmetic monodromy. Indeed, all power sums at every point are integral. At a finite place of a splitting field, the series $\sum_{j\geq1}w_jZ^{j-1}$ is analytic for $|Z|<1$ and equals $\sum_i\alpha_i/(1-\alpha_i Z)$. A nonintegral eigenvalue would give an uncancellable pole there (the multiplicity is a nonzero integer). Hence every $\alpha_i$ is integral. Purity and Kronecker imply roots of unity of bounded degree, hence finitely many possible characteristic polynomials. Chebotarev and reductivity of the arithmetic Zariski closure then imply that its identity component is trivial. The fixed number field here follows from the trace formulas and Newton identities. This implication does not require the arithmetic determinant to be known in advance.

For arbitrary $\theta$, geometric finiteness need not be inferred from integrality of a particular weight-zero normalization without a justification of the converse. Instead put
\[
 \mathcal W=\mathcal V\boxtimes\mathcal V^\vee\quad\text{on }X\times X.
\]
\begin{proposition}\label{tensorcriterion}
 $G_\geom(\mathcal V)$ is finite if and only if $G_\arith(\mathcal W)$ is finite. Equivalently, all the Frobenius traces of $\mathcal W|_{T\times T}$ are algebraic integers.
\end{proposition}
\begin{proof}
 If $G_\geom(\mathcal V)$ is finite, a power of an arithmetic Frobenius acts by a scalar on $\mathcal V$, since its conjugation action on the finite group has finite order and the representation is geometrically irreducible. On $\mathcal W$ this scalar cancels. Its geometric image is contained in the product of two finite images, and a finite-degree extension of the base field makes its arithmetic image finite. Conversely restriction of $\mathcal W$ to a geometric slice $X\times\{s\}$ gives a direct sum of copies of $\mathcal V$ geometrically, so finiteness of $\mathcal W$ implies finiteness of $\mathcal V$. The external tensor product is geometrically irreducible: the images of the two geometric slices contain the respective factors acting separately. Apply the spectral implication above and use the dense-open surjectivity on $T\times T$. The other implication follows because finite-order eigenvalues are integral.
\end{proof}
This is the role of the e\~ne product in our extension: the paired spectral ghosts at independent parameter points remove an otherwise uncontrolled scalar. It is not necessary to compute any large tensor matrix. For the normalized sheaf on $T\times T$, the first ghost is the product of the two normalized traces; the dual trace uses $\theta^{-1}$ and $\psi^{-1}$ by purity. At every finite place the normalization of the product has valuation $-f$ at $p$ and zero away from $p$.

\section{A factorized Mellin formula}
Let $m=k+1$. Choose a compatible Teichm\"uller character $\omega$ at a place above $p$ and write $\theta_K=\omega^{-H}$, $\xi_i=\omega^{-a_i}$, with $0\leq a_i<M$, $0\leq H<M$. Set $g_K(\xi;\psi)=\sum_{y\in K^\times}\xi(y)\psi_K(y)$, with $g_K(1;\psi)=-1$. The multiplicative Mellin transform of $S_{E,\theta,K}$ over the whole coefficient torus is
\begin{equation}\label{Mellin}
 \sum_{s\in(K^\times)^m}\left(\prod_i\xi_i(s_i)\right)S_{E,\theta,K}(s)
 =M\,\mathbf1_{\sum_i E_i a_i\equiv H\; (\mathrm{mod}\;M)}\prod_i g_K(\xi_i;\psi)
  +\mathbf1_{\theta=1,\;a_0=\cdots=a_k=0}M^m .
\end{equation}
For $x\ne0$, substitute $y_i=s_i x^{E_i}$ independently for each $i$. The sum over $x$ is $M$ or zero by multiplicative orthogonality. The second term is exactly the contribution of $x=0$. In the exceptional all-trivial case the transform equals
\[
 M\bigl(M^{m-1}+(-1)^m\bigr),
\]
which is divisible by $Q$, since $M\equiv-1\pmod Q$. This term can never obstruct integrality at the normalization $p^{-f/2}$.

Let $s_p(a)$ denote the sum of the base-$p$ digits of $a$. Stickelberger's valuation formula, with $v_p(p)=1$, gives
\[
 v_p(g_K(\omega^{-a};\psi))=\frac{s_p(a)}{p-1}\qquad(0\leq a<M).
\]
It also holds for the trivial character with digit sum zero. The normalization and the Mellin inverse divide by $p^{f/2}$ and by $M^m$, respectively; only the first affects the $p$-adic valuation. Multiplication of the additive character by a nonzero constant multiplies the Gauss sum by a root of unity.

\begin{theorem}[Single and paired digit criteria]\label{digit}
 For $r=1$ the following condition, and for $r>1$ the same condition with no all-zero exception, is equivalent to finite arithmetic monodromy of the chosen normalized sheaf $\mathcal V$:
 \begin{equation}\label{single}
 \sum_i s_p(a_i)\geq\frac{f(p-1)}2,\qquad
 \sum_i E_i a_i\equiv H\pmod M,
 \end{equation}
 for all allowed $f$ and all $a_i\in[0,M-1]$, excluding the all-zero tuple when $r=1$. At every place over $p$, write $H=M h/r$ with $h$ coprime to $r$ (and $H=0$ when $r=1$); the condition is to hold for all these conjugates. For $r>1$, geometric finiteness is equivalent to
 \begin{equation}\label{paired}
 \sum_i s_p(a_i)+\sum_i s_p(b_i)\geq f(p-1),\quad
 \sum_i E_i a_i\equiv H,\quad \sum_i E_i b_i\equiv-H\pmod M,
 \end{equation}
 for all these $f,H$ and all canonical digit tuples. For $r=1$ or $2$, \eqref{single} alone is equivalent to geometric finiteness.
\end{theorem}
\begin{proof}
 Mellin inversion and \eqref{Mellin} give \eqref{single} exactly, including the trivial-character correction. All other places cause no obstruction. The arithmetic implication follows by the spectral argument in Section 2; its converse is immediate. For $r>1$, perform Mellin transformation separately in the two coefficient tuples for $\mathcal W$. It factors as the product of two transforms \eqref{Mellin}, the second with the inverse characters $\theta^{-1},\psi^{-1}$ in place of $\theta,\psi$. Neither factor has a correction from $x=0$. The valuations of the products give precisely \eqref{paired}. Use Proposition \ref{tensorcriterion}. For $r=2$, the two congruences are identical; duplicating a negative witness for \eqref{single} gives a negative witness for \eqref{paired}, and the converse follows by summing two single inequalities. For $r=1$ the same argument applies to nonzero canonical tuples; the exceptional all-trivial transform has normalized valuation at least $f/2$, and if all nonzero tuples pass the single test then it causes no difficulty in the paired test either. This proves the claimed equivalences.
\end{proof}
\begin{remark}
 For a non-self-dual twist we do not assert that a failure of \eqref{single} by itself proves infinite geometric monodromy. The paired test is exact without that assertion. The distinction is important because weight zero alone does not force the constant scalar to be torsion. For a character of order $r$, varying the place above $p$ allows every primitive $r$-th root as the Teichm\"uller value (equivalently all numerators $h$ prime to $r$). Redundancies among these tests are harmless.
\end{remark}

\section{The finite carry graphs}
Write $S=\sum_i E_i$ and let $d_0=\operatorname{ord}_r(p)$ for $r>1$ and $d_0=1$ for $r=1$. The character is defined over $\F_{p^{d_0}}$. Fix a numerator $h$ as in Theorem \ref{digit}. For $f$ divisible by $d_0$, the digits of $H=h(p^f-1)/r$ are periodic, obtained by repeating the $d_0$ digits $H_j$ of $h(p^{d_0}-1)/r$, in least-significant-first order. In the trivial case put $H_j=0$.

For the single test construct the following directed weighted graph. Its vertices are $(j,c)$, with $j\in\Z/d_0\Z$, $0\leq c\leq S$ (use $1\leq c\leq S$ for $r=1$). For each digit tuple $u=(u_i)\in\{0,\ldots,p-1\}^m$ such that
\begin{equation}\label{edge}
 \sum_i E_i u_i+c=H_j+pc',
\end{equation}
 there is an edge $(j,c)\to(j+1,c')$ of weight
\begin{equation}\label{weight}
 w(u)=2\sum_i u_i-(p-1).
\end{equation}
\begin{theorem}[Exact single graph]\label{graphthm}
 Condition \eqref{single} holds if and only if each graph has no negative directed cycle. Equivalently there is an integer potential $L$ on its vertices with $w(u)+L(j,c)-L(j+1,c')\geq0$ for every edge. It is enough to test digit lengths $f\leq S$ if $r=1$, and $f\leq d_0(S+1)$ otherwise, with $d_0\mid f$.
\end{theorem}
\begin{proof}
 On a closed walk of length $f$, multiply \eqref{edge} at its $j$-th step by $p^j$ and sum. With $a_i$ represented by the $i$-th digit word one obtains $\sum E_i a_i=H+Mc_0$. The total weight is $2\sum_i s_p(a_i)-f(p-1)$. Conversely for any admissible tuple define $c_0=(\sum E_i a_i-H)/M$. It is an integer between $0$ and $S$; division in \eqref{edge} reconstructs the successive carries, which lie in the same interval. In fact the numerator defining each next carry is greater than $-p$ and at most $pS$, so divisibility gives the bounds. Congruence and the initial identity ensure divisibility at every step and closure at step $f$.

 A cycle can start at any phase; rotating it to phase zero gives the required digit order. For $r=1$, a nonzero canonical tuple has $c_0>0$, and an edge entering carry zero from a positive carry cannot occur. The removed carry-zero loop represents only the excluded zero tuple. A closed walk can have a noncanonical word $a_i=M$, but then its weight is at least $f(p-1)>0$, so no negative witness can arise in this way. For $r>1$ the all-zero word is incompatible with the congruence. This proves exactness. Every negative closed walk contains a negative simple cycle, whose length is at most the number of vertices. The potential is given by shortest paths after adjoining a source with zero-weight edges to all vertices. Summing the potential inequalities around a cycle proves the converse.
\end{proof}

\begin{theorem}[Exact geometric graph for all twists]\label{pairgraph}
 For $r>1$, form a graph with vertices $(j,c,d)$, $0\leq c,d\leq S$, and edges satisfying
 \[
 \sum E_i u_i+c=H_j+pc',\qquad
 \sum E_i v_i+d=(p-1-H_j)+pd'.
 \]
 Give this edge weight $\sum_i(u_i+v_i)-(p-1)$. Then $G_\geom$ is finite exactly when these graphs (one for each primitive numerator $h$) have no negative cycles. The bound on digit length is $d_0(S+1)^2$. For $r=1,2$ the smaller single graph of Theorem \ref{graphthm} suffices.
\end{theorem}
\begin{proof}
 For $r>1$ the digits of $M-H$ are $p-1-H_j$. Apply the carry argument simultaneously to the two congruences of \eqref{paired}. If any word is noncanonical, its digit sum already equals $f(p-1)$; it cannot give a negative witness. The phase and cycle arguments are unchanged. The final assertion is Theorem \ref{digit}.
\end{proof}

\paragraph{Efficient compression.} For each integer $t$, compute
\[
 C_E(t)=\min\{\sum u_i:\ \sum E_i u_i=t,\ 0\leq u_i<p\},
\]
with $+\infty$ when impossible. Start at $C_{\varnothing}(0)=0$ and successively convolve with the lists $(E_i u,u)$ in the min-plus semiring. For fixed endpoints the minimum edge weight is $2C_E(H_j+pc'-c)-(p-1)$, so all other parallel edges may be dropped. A straightforward dynamic program costs $O(mp^2S)$ operations; the single graph has at most $d_0(S+1)^2$ edges after compression. Bellman--Ford then gives a finite exact test, using integer arithmetic only. The pair graph may be built explicitly; its edge weights can likewise be compressed. For computation one can instead use the minimum mean cycle weights of the two single graphs: a negative paired cycle exists if and only if the two minimum means sum to a negative number. Indeed any paired walk projects to closed walks; conversely repeat two minimizing cycles to equalize their lengths and rotate them to the same phase. The weights in the paired graph are half the sum of the two single weights. Grouping a full phase period into one step by min-plus matrix multiplication gives the same test and avoids the quadratic blow-up in vertex count. All bounds here are digit/Mellin tests on the enlarged torus (or its square), not assertions about the same small trace-degree bound on the slice $s_0=1$.

\section{Uniform proof for the infinite families}
\begin{lemma}\label{multiple}
 For every positive integer $N$ divisible by $p^f-1$, one has $s_p(N)\geq f(p-1)$.
\end{lemma}
\begin{proof}
 Fold the base-$p$ digits modulo $f$, and perform cyclic carries until every coordinate is at most $p-1$. Each carry reduces the total digit sum by $p-1$ and preserves the residue; the total remains positive. The resulting nonzero word represents a positive multiple of $p^f-1$ not exceeding $p^f-1$, hence has all digits equal to $p-1$.
\end{proof}
\begin{proposition}[Quadratic-exponent certificate]\label{quad}
 Suppose there is an integer $e\geq1$ divisible by $r$ such that each $e E_i$ is either a sum of two powers of $p$ (allowing equal powers), or a single power of $p$. Then \eqref{single} holds. In particular $G_\geom$ is finite.
\end{proposition}
\begin{proof}
 Multiplying the congruence in \eqref{single} by $e$ gives $\sum_i e E_i a_i\equiv0\pmod M$. Outside the all-zero exception this is a positive integer. By Lemma \ref{multiple} and subadditivity of digit sum,
 \[
 f(p-1)\leq s_p\left(\sum_i e E_i a_i\right)\leq\sum_i s_p(e E_i a_i)\leq2\sum_i s_p(a_i).
 \]
 Multiplication by a power of $p$ preserves digit sum. The result holds at every conjugate of the character and in every extension.
\end{proof}

We now apply this elementary certificate to the four infinite families. In the table $q=p^a$ and $n,m_i$ have the gcd, parity and ordering conditions of the target theorem; they are not needed for this sufficiency proof beyond ensuring that the displayed exponents are integers and the twist has the specified order. A terminal $B_k=1$ is allowed where indicated.
\begin{center}
\begin{tabular}{@{}lllc@{}}
\toprule
Case & Exponents & Character order & $e$ \\
\midrule
(i) & $(q^n+1)/2,\ (q^{m_i}+1)/2$ & $r\mid2$ & $2$\\
(i-bis) & $q^n+1,\ q^{m_i}+1,\ 1$ & $r=1$ & $1$\\
(ii) & $q^n+1,\ q^{m_i}+1$ (or terminal $1$) & $r=1$ & $1$\\
(iii) & $(q^n+1)/(q+1),\ (q^{m_i}+1)/(q+1)$ & $r\mid q+1$ & $q+1$\\
\bottomrule
\end{tabular}
\end{center}
This proves finiteness for every member, not only the small numerical examples. The argument works simultaneously in characteristic two and odd characteristic. It does not identify a Weil representation or its image: the digit argument only addresses integrality and finiteness. It is also valid for $q^n\leq8$ in characteristic two whenever the exponents satisfy the original hypotheses.

\section{Explicit potentials for the six exceptional cases}
For the trivial character the potential below is indexed by $c=1,\ldots,S$; for the quadratic character it is indexed by $c=0,\ldots,S$. The phase period is one in both cases. In the table $N$ is the vertex count and $J$ the number of distinct directed endpoint pairs retained by the compression (unreachable pairs are omitted). The cases (vii) and (viii) are certified for the maximal coefficient set, which proves finiteness for every subset by setting the omitted digit variables to zero in \eqref{single}, or by specialization.
\begin{center}
\begin{tabular}{@{}cclcrr@{}}
\toprule
Case & $p$ & $E$ & $r$ & $N$ & $J$\\\midrule
(iv)&2&$(13,3,1)$&1&17&68\\
(v)&3&$(23,5,1)$&2&30&270\\
(vi)&3&$(7,5,1)$&2&14&107\\
(vii)&3&$(7,4,2,1)$&1&14&135\\
(viii)&3&$(5,4,2,1)$&1&12&100\\
(ix)&5&$(3,2,1)$&1&6&30\\
\bottomrule
\end{tabular}
\end{center}
Here are the actual potentials, in increasing carry order. Trailing zero entries are indicated by an underbrace with their number; all entries are integers.
\begin{align*}
 L_{\rm(iv)}&=(-4,-3,-2,-2,-3,-1,-3,-1,-2,-2,-1,\underbrace{0,\ldots,0}_{6}),\\
 L_{\rm(v)}&=(-8,-6,-4,-6,-4,-6,-4,-2,-4,-6,-4,-2,-4,-2,\\[-2pt]
 &\hspace{22mm}-4,-6,-4,-2,-4,-2,-4,-2,\underbrace{0,\ldots,0}_{8}),\\
 L_{\rm(vi)}&=(-6,-4,-6,-4,-2,-4,-2,\underbrace{0,\ldots,0}_{7}),\\
 L_{\rm(vii)}&=(-4,-2,-2,-2,-2,\underbrace{0,\ldots,0}_{9}),\\
 L_{\rm(viii)}&=(-4,-4,-2,-2,\underbrace{0,\ldots,0}_{8}),\\
 L_{\rm(ix)}&=(-4,-2,0,0,0,0).
\end{align*}
Each entry is a shortest-path potential for the compressed graph. For verification, compute $t=H_0+pc'-c$, look up $C_E(t)$ and check
\[
 2C_E(t)-(p-1)+L(c)-L(c')\geq0
\]
for every reachable pair. There are exactly $610$ checks for the six rows together. For example, in the $Co_3$ case, $p=3$, $H_0=1$ and $c=1$. The digit tuple $(0,1,1)$ gives $5+1+1=7=1+3\cdot2$, hence weight $2$ and reduced weight $2+L(1)-L(2)=0$. (The same inequality is checked for the minimum weight among parallel edges.) The exact reference algorithm in the appendix reproduces all six lists. Thus the finite-monodromy assertions for the systems of types $2.G_2(4)$, $Co_3$, $\Sp_6(2)$, $6_1.\PSU_4(3)$, $\Sp_4(3)$ (possibly with a cyclic factor), and $\SL_2(5)\times C_5$ have independent finiteness certificates. The group names in this sentence, except for the last one proved below, are the identifications reported in \cite[Theorem 11.2.3]{KT}, not consequences of the potentials.

\section{An independent exclusion and bounded classification}
\subsection{A uniform bound on the characteristic for fixed exponents}
The graph can also give exclusions without invoking any classification of linear groups. We record a coarse bound uniform in $r$.
\begin{proposition}\label{primebound}
 For $A\geq4$ and $p-1>4A^2$, all the systems satisfying the gcd hypothesis have infinite geometric monodromy, whatever the character order. For $A=3$, finite geometric monodromy is possible only for $p=5$ and the trivial character (case (ix)).
\end{proposition}
\begin{proof}
 Because the $B_i$ generate $\Z/A\Z$, every residue modulo $A$ is a sum of at most $A-1$ of the $B_i$ with repetitions: use a shortest path from zero in the directed Cayley graph. Such a sum $t_0$ is at most $(A-1)^2$. Thus any integer $t$ with $(A-1)^2\leq t\leq2(p-1)$ is a nonnegative combination of the exponents with total coefficient sum at most $t/A+(A-1)$. Its coefficients are at most $p-1$ when $p-1>4A^2$ (the coefficient of $A$ is at most $2(p-1)/A$). For $r=1$ use the loop $c=c'=1$, $t=p-1$, with the resulting digit sum less than $(p-1)/2$. For $r>1$ use paired constant carries $c=d=1$ in every phase. The two targets are $p-1+H_j$ and $2(p-1)-H_j$, with sum $3(p-1)$. Their combined digit sum is at most $3(p-1)/A+2(A-1)<p-1$; every edge of the resulting periodic walk has negative paired weight. Theorem \ref{pairgraph} gives the exclusion.

 If $A=3$, the only possible exponent list is $(3,2,1)$, with $p\geq5$. Every digit $t\geq0$ is a sum of $1,2,3$ with total coefficient sum $\lceil t/3\rceil$. For a nontrivial twist use $c=d=0$ and targets $H_j,p-1-H_j$. The combined cost is at most $(p-1+4)/3<p-1$, hence the paired graph is negative. For the trivial character use a carry-one loop representing $p-1$ with $\lceil(p-1)/3\rceil$ digits. Its weight is negative for every prime $p\geq7$. For $p=5$ the potential in Section 6 proves finiteness.
\end{proof}
The bound is not claimed sharp. It gives a finite characteristic range for any fixed $A$, independently of the character order; it does not bound the order itself.

\subsection{A bounded exhaustive computation}
To test how much of the target list is recovered without its one-parameter classification theorems, we ran the exact algorithms over two explicit boxes:
\begin{align*}
 &3\leq A\leq23,\quad p\text{ prime},\quad p\leq2A-1,\quad r=1,2\ (p\nmid r);\\
 &3\leq A\leq23,\quad p\in\{2,3,5,7,11\},\quad p\leq2A-1,\quad 3\leq r\leq12,\quad p\nmid r.
\end{align*}
The first box has 301 triples $(p,A,r)$, the second 572. In both boxes $p\nmid A$ is imposed and all $k\geq2$ are allowed. The cutoff $p\leq2A-1$ here is a computational choice for comparison, not an asserted general theorem of this note. To reduce the enumeration, for each triple we test the two-exponent systems $(A,B)$ for every $B<A$ prime to $p$. Failure rules out any larger set containing $B$: in the graph criterion put all the other digit variables equal to zero. This argument is purely arithmetic and does not require the two-exponent system to be geometrically irreducible. We then test all subsets of the surviving exponents having size at least two and total gcd one. Positive sets are downward closed under deletion of exponents; when reporting maximal sets, retain only their gcd-one subsets of size at least two. For $r>2$ the paired test is used, not the stronger single test.

\begin{center}
\small
\begin{tabular}{@{}rrcl@{\qquad}rrcl@{}}
\toprule
$p$&$A$&$r$&Maximal $\{B_i\}$&$p$&$A$&$r$&Maximal $\{B_i\}$\\\midrule
2&5&1&$\{3,1\}$&3&10&1&$\{4,2,1\}$\\
2&9&1&$\{5,3,1\}$&3&14&1&$\{5,2,1\}$\\
2&11&1,3&$\{3,1\}$&3&14&2&$\{5,2,1\}$\\
2&13&1&$\{3,1\}$&3&23&2&$\{5,1\}$\\
2&17&1&$\{9,5,3,1\}$&5&3&1&$\{2,1\}$\\
3&4&1&$\{2,1\}$&5&6&1&$\{2,1\}$\\
3&5&1&$\{4,2,1\}$&5&13&1,2&$\{3,1\}$\\
3&5&2&$\{2,1\}$&7&8&1&$\{2,1\}$\\
3&7&1&$\{4,2,1\}$&11&12&1&$\{2,1\}$\\
3&7&2&$\{5,1\}$&13&14&1&$\{2,1\}$\\
&&&&17&18&1&$\{2,1\}$\\
&&&&19&20&1&$\{2,1\}$\\
\bottomrule
\end{tabular}
\end{center}
All these entries have exact certificates (integer potentials for $r=1,2$; a paired minimum-mean test for $r=3$). The latter case also has the direct proof of Proposition \ref{quad} with $q=2,e=3,n=5$. The full enumeration can be reproduced by the accompanying Python file. No classification list is used as a filter. The remaining triples and admissible subsets in the two boxes fail the graph criterion. The table agrees with the exponent/character families of the online Theorem 11.2.3 apart from the following small characteristic-two issue.

\subsection{Certified missing cases in the online statement}
The online manuscript, p.~274, includes the extra requirement $q^n>8$ in (ii). The graph finds $(p,E,r)=(2,(5,3,1),1)$ with potential
\[
 (-3,-2,-2,-1,0,0,0,0,0),
\]
and $(2,(9,5,3,1),1)$ with potential
\[
 (-4,-3,-3,-2,-3,-2,-2,-1,-1,0,0,0,0,0,0,0,0,0).
\]
Every gcd-one subset of size at least two of the latter coefficient set is also finite. These are quadratic exponents ($5=2^2+1$, $9=2^3+1$), so there is also a direct proof by Proposition \ref{quad}. None is covered by the other cases of the displayed list. Thus the literal finiteness equivalence in the online version needs a small-rank qualification or correction; the bound may have been intended only for the subsequent group-identification formula. We do not assert that the published book has the same issue, nor do we assign the small-rank groups without proof.

\paragraph{What the enlargement establishes.} Let $\mathcal L$ be the set of admissible inputs satisfying the literal finiteness list in the online theorem, let $\mathcal F$ be the set of all admissible inputs with finite geometric monodromy, and let $\mathcal M$ consist of the two maximal characteristic-two cases just exhibited and their admissible subfamilies. The positive certificates prove
\[
 \mathcal L\subsetneq \mathcal L\cup\mathcal M\subseteq\mathcal F.
\]
The first inclusion is strict, since the exhibited cases are absent from $\mathcal L$. Within the two explicitly enumerated boxes, the computation finds no further exceptions. However, the second inclusion has not been proved to be an equality globally. Neither the finite-state character of the test nor its exactness for every individual input provides a uniform bound on the infinitely many possible inputs. In particular, we cannot certify that the enlarged list is exhaustive.

\section{Independent group identification in case (ix)}
Here $p=5$ and the system has rank two. We can go beyond a finiteness certificate without using the target classification theorem. Let $\mathcal A$ be the rank-two Airy sheaf on $\A^1$ with normalized trace $-p^{-f/2}\sum_x\psi_K(x^3+v x)$. Its finiteness follows either from the specialization of case (ix), already certified, or from the exponent certificate for $(3,1)$ with $e=2$. Its geometric irreducibility follows from Fourier transform of the rank-one Artin--Schreier sheaf of $x^3$ (alternatively the mean-square computation over $v$ gives exactly one). The change $x\mapsto-x$ makes its normalized traces real; purity and Chebotarev give self-duality. By irreducibility the form is alternating or symmetric. A finite quotient of the geometric fundamental group of $\A^1$ has no nontrivial quotient of order prime to $5$: such a cover of the projective line is at most tamely ramified over infinity and is trivial by Riemann--Hurwitz. A symmetric form in dimension two would place the group in $\mathrm O_2$ with trivial determinant quotient, hence in the abelian $\mathrm{SO}_2$, contradicting irreducibility. Therefore the group lies in $\SL_2$. It has order divisible by $5$, and the classical classification of finite subgroups of $\SL_2(\mathbb C)$ now leaves only the binary icosahedral group: cyclic groups are reducible, binary dihedral groups have a quotient of order two, and the binary tetrahedral and octahedral groups have orders prime to $5$. The binary icosahedral group is $\SL_2(5)$.

For the two-parameter system translate $x=y-t/3$ in characteristic $5$:
\[
 x^3+t x^2+u x=y^3+v y+c(t,v),\quad
 v=u-t^2/3,\qquad c(t,v)=-t^3/27-tv/3.
\]
The coordinate change $(t,u)\mapsto(t,v)$ is an automorphism of $\A^2$. The system is the pullback of $\mathcal A$ in the $v$-coordinate, tensored with the rank-one Artin--Schreier sheaf of $c(t,v)$. Its group is contained in the product of the two images. On the slice $t=0$ we obtain $\SL_2(5)$, with the rank-one factor trivial. On $v=0$ we obtain the cyclic group $C_5$ from the nontrivial Artin--Schreier sheaf of $-t^3/27$ (degree three prime to $5$), with the Airy factor geometrically constant. The scalar $C_5$ has trivial intersection with $\SL_2(5)$, so
\[
                         G_\geom=\SL_2(5)\times C_5.
\]
Together with Proposition \ref{primebound}, this independently recovers the complete $A=3$ part of the target theorem, including the group.

\section{What remains for a full independent classification}
The exact geometric graph theorem is a uniform replacement for invoking a finite-monodromy classification to decide a specified tuple $(p,E,r)$. For the closed-form theorem of Katz--Tiep, two tasks remain distinct:

\paragraph{Global necessity.} Prove directly that the absence of a negative cycle forces the exponents to lie in the listed families (with the small-rank qualification), with the indicated restrictions on $r$. The bounded scan does not prove this statement for unbounded $A$ or $r$, nor does it exclude further missing cases outside the characteristic cutoffs of the two boxes. Proposition \ref{primebound} removes unbounded $p$ for fixed $A$, but a uniform order bound or a structural classification of the periodic character shifts is still needed. The strong restrictions on the allowable single-coefficient tests and the min-plus product of phase matrices suggest an arithmetic route. No such global necessity argument is claimed here.

\paragraph{Group identification.} Finiteness of the spectra does not by itself identify a finite matrix group. To use the e\~ne formalism beyond finiteness one can compute tensor invariants. For instance, for a known finite system over a finite extension where arithmetic and geometric images coincide, put $\chi(g)=\tr(g|V)$ and $D=\dim V$. The quantity
\[
 I_j=\frac{1}{|G|}\sum_{g\in G}|1+\chi(g)|^{2j}
\]
is the dimension of invariants of $(1\oplus V)^{\otimes j}\otimes(1\oplus V^\vee)^{\otimes j}$. It can in principle be computed by the trace formula from the ghosts of $P\star Q$ and direct sums. Since the representation of the image is faithful, $|1+\chi(g)|\leq D+1$ with equality only at $g=1$. Consequently
\[
 \lim_{j\to\infty}\frac{I_j}{(D+1)^{2j}}=\frac1{|G|}.
\]
This is an exact group-order recovery principle, but to turn it into an effective independent recognition of $Co_3$, $2.G_2(4)$ and the other groups one needs effective invariant computations and a recognition argument; group order alone would not suffice. For systems with arithmetic image larger than the geometric image the arithmetic Frobenius action on coinvariants must be retained, or a suitable base extension must be justified. The method is a continuation of the tensor/Witt formalism, not a proof of the remaining identifications.

\paragraph{Conclusion.} We have proved all positive finiteness assertions by an independent arithmetic route, obtained an exact necessary and sufficient finite-state criterion for each fixed input, and detected and certified missing cases in the literal online list. These results yield a strictly enlarged list, which is exhaustive within the stated computational boxes, but whose global exhaustiveness we cannot certify. We have also proved the group identification in case (ix). A global necessity argument and the remaining group identifications require additional work. This is the precise extent of our independent recovery and extension of the finiteness assertions of Theorem 11.2.3.

\appendix
\section{Reference implementation for the potentials}
The following Python code is sufficient to construct and verify the integer certificates in Sections 6--7. For general $r>2$ one may construct the paired graph directly using Theorem \ref{pairgraph}; the companion script additionally implements the faster min-plus block method and the bounded enumeration. In the code $h/r$ is the character shift, and $E$ is a tuple of exponents.
\small
\begin{verbatim}
def costs(p, E):
    D = {0: 0}
    for e in E:
        H = {}
        for t, w in D.items():
            for u in range(p):
                v = t + e*u
                H[v] = min(H.get(v, float('inf')), w+u)
        D = H
    return D

def graph(p, E, h=0, r=1):
    S = sum(E); q = p; f = 1
    while (q-1) % r:
        q *= p; f += 1
    H = (q-1)*h//r
    digits = []
    for _ in range(f):
        H, b = divmod(H, p); digits.append(b)
    C = range(1, S+1) if r == 1 else range(S+1)
    V = [(j,c) for j in range(f) for c in C]
    I = {v:i for i,v in enumerate(V)}
    D = costs(p,E); edges = []
    for j,c in V:
        for d in C:
            t = digits[j]+p*d-c
            if t in D:
                edges.append((I[j,c], I[(j+1)%f,d],
                              2*D[t]-(p-1)))
    return V,edges

def potential(V, edges):
    L = [0]*len(V)
    for _ in V:
        changed = False
        for i,j,w in edges:
            if L[j] > L[i]+w:
                L[j] = L[i]+w; changed = True
        if not changed:
            assert all(w+L[i]-L[j]>=0 for i,j,w in edges)
            return L
    return None              # negative cycle

examples = [(2,(13,3,1),0,1),(3,(23,5,1),1,2),
            (3,(7,5,1),1,2),(3,(7,4,2,1),0,1),
            (3,(5,4,2,1),0,1),(5,(3,2,1),0,1)]
for p,E,h,r in examples:
    V,edges = graph(p,E,h,r)
    print(p,E,len(V),len(edges),potential(V,edges))
\end{verbatim}
\normalsize
For an independent direct implementation of the paired test use vertices $(j,c,d)$ and loop over all target carries $(c',d')$. If both integers $H_j+pc'-c$ and $p-1-H_j+pd'-d$ occur in the dictionary $C_E$, assign their costs' sum minus $p-1$ to the edge. Run the same potential routine. The phase count is $d_0$, not $f$; the algorithm checks every extension degree at once. For the faster method a period is composed with min-plus matrix products; the companion script computes exact rational minimum cycle means using path-length dynamic programming and verifies each mean by a potential at zero shifted weight and a zero-reduced-weight cycle. Thus the bounded enumeration uses exact integer and rational operations rather than a numerical eigenvalue tolerance.

\end{document}